\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathcal V}
\newcommand{\cR}{\mathcal R}
\DeclareMathOperator{\Ein}{Ein}
\DeclareMathOperator{\Ci}{Ci}
\DeclareMathOperator{\Si}{Si}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\trdeg}{trdeg}
\title{A winding principle for exponential integrals\\and Bessel functions}
\author{Christopher D. Long}
\date{4 January 2027}
\hypersetup{pdftitle={A winding principle for exponential integrals and Bessel functions},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Collect Euler's constant, values of the exponential integral, exponentials and Bessel values
$I_0,I_0',K_0,K_0'$ at algebraic points into one vector $P$. A turn of the argument about zero acts on such vectors by a
one-parameter unipotent group. Assuming the arithmetic interpolation comparisons of OpenAI and Gu, and for ordinary periods
the frame theorem of the author, we prove that the Zariski closure of $P$ over the field $F$ of ordinary periods contains a full orbit of this group.
The same holds with values of Kummer functions $U(a,1,z)$, $a\in\Q\setminus\Z$, and of multiple Bessel integrals. Consequences follow by elementary geometry. Euler's constant is transcendental over $F(u)$ for every polynomial $u$ in
exponentials and in values of $\Ein$, $J_0$ and $J_0'$ at algebraic points. For every nonzero algebraic $x$ the numbers $e^{ix},\Ci(x),\Si(x)$ are algebraically
independent, and $Y_0(x)/J_0(x)$ is transcendental over $F$. All nonzero zeros of $Y_n$, of $\Ci$ and of $\mathrm{Ei}$ are transcendental, among them the logarithm of
the Ramanujan--Soldner constant, and so are those of $U(a,c,z)$ for $a\in\Q$, $c\in\Z$, unless $U$ is a power of $z$ times a polynomial. Kernels with powers of $\log t$ give Powers' generalized Euler--Gompertz constants $\delta^{(n)}$: any two of the numbers
$\delta^{(1)},\delta^{(2)},\dots$ are algebraically independent, so are $\delta^{(m)}$ and $\Gamma^{(n)}(1)$ for all $m,n\ge1$, and so are $e,\Gamma^{(n)}(1),\delta^{(n)}$ for every $n$.
\end{abstract}

\section{Introduction}
\subsection{Results}
OpenAI proved that Euler's constant $\gamma$ is transcendental by arithmetic interpolation \cite{II}, and Gu adapted the method to prove that $\gamma$ and
the Euler--Gompertz constant are algebraically independent \cite{Gu}. The author extended the comparison to the exponential integral $E_1(\alpha)$ at every
nonzero algebraic argument \cite{One} and allowed ordinary periods as coefficients \cite{Ord}. This paper isolates what these arguments prove about the position
of a single point in affine space, and derives from it transcendence results for several classical families.

A positive turn of $s$ about zero adds $-2\pi i$ to $-\gamma-\log s$ and to every $E_1(\alpha s)$, and adds a multiple of $I_0(\lambda s)$ to $K_0(\lambda s)$. These
translations form a one-parameter unipotent group $T$ acting on a vector $P$ of such values at $s=1$ (Section~\ref{sec:principle}). Theorem~\ref{main} states that
the Zariski closure of $P$ over the field of ordinary periods contains a full $T$-orbit. Sections~\ref{sec:cons1}--\ref{sec:cons2} deduce the following, among others.
\begin{itemize}
\item $\gamma$ satisfies no monic equation over the ring generated over ordinary periods by all $e^\alpha$, $\Ein(\alpha)$, $I_0(\alpha)$, $I_0'(\alpha)$, and is transcendental
over $F(u)$ for each element $u$ of that ring (Corollary~\ref{gam}).
\item For nonzero algebraic $x$, the numbers $e^{ix},\Ci(x),\Si(x)$ are algebraically independent, and $\pi,\Ci(x),\Si(x)$ are, except for at most one $x$ up to sign
(Corollary~\ref{values}).
\item Nonzero zeros of $E_1$, $\mathrm{Ei}$, $\Ci$, $\mathrm{Chi}$, $Y_n$ and of $J_n\cos\theta+Y_n\sin\theta$ with $\cot\theta\in F$ are transcendental (Corollaries~\ref{zeros} and~\ref{bes}).
\item For Laplace integrals $\int_a^\infty e^{-\alpha t}R(t)\,dt$ with $R$ rational and one nonzero residue, a dichotomy between algebraic multiples of $e^{-\alpha a}$ and
numbers transcendental over $F(e^{\alpha})$ (Corollary~\ref{values}(v)).
\item Powers' generalized constants $\delta^{(n)}$ are transcendental over $F(e)$ and pairwise independent, and $\delta^{(m)},\Gamma^{(n)}(1)$ are independent. For each $n$ the three numbers $e,\Gamma^{(n)}(1),\delta^{(n)}$ are independent (Corollaries~\ref{pow}, \ref{pairs} and~\ref{triples}).
\item The numbers $e,\mathrm{li}(e)$ and the Euler--Gompertz constant are algebraically independent, and so are the values at two distinct positive rational numbers of $\int_0^\infty e^{-t}(1+xt)^{-1}dt$ (Corollaries~\ref{values}(vii) and~\ref{pairs}).
\item For $a\in\Q$ and $c\in\Z$ the nonzero zeros of $U(a,c,z)$ are transcendental, unless $U(a,c,z)$ is a power of $z$ times a polynomial. The nonzero zeros of the integrals \eqref{Kq} are transcendental (Corollaries~\ref{dich} and~\ref{hyp}).
\end{itemize}

\paragraph{Changes in this version.} Version 1 is Hexagon 2701.03956v1. New are the blocks of Kummer and multiple Bessel type in Theorem~\ref{main}(a), Corollaries~\ref{pairs}, \ref{triples}, \ref{four}, \ref{gq}, \ref{kum}, \ref{dich}, \ref{hyp} and \ref{values}(vii), and the explanation in Section~\ref{sec:limits}
why $Y_0(x)$ itself is not reached. The results of version 1 are unchanged.

\subsection{Some particular constants}
Under the inputs of Section~\ref{sec:inputs}, each number in Table~\ref{tab:constants} is transcendental, in the stronger form indicated. We found no earlier proof of transcendence for any of them.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Number & Value & Assertion \\
\midrule
$\Ci(1)$ & $0.3374039229\ldots$ & $e^i,\Ci(1),\Si(1)$ algebraically independent\\
$\mathrm{Ei}(1)=\mathrm{li}(e)$ & $1.8951178163\ldots$ & transcendental over $F(e)$\\
$\mathrm{Chi}(1)$ & $0.8378669409\ldots$ & transcendental over $F(e)$\\
$\int_0^\infty e^{-t}(1+t^2)^{-1}dt$ & $0.6214496242\ldots$ & transcendental over $F(e^i)$, $\overline{\Q}(e^i,\Si(1))$\\
$\delta(2)=\int_0^\infty e^{-t}(1+2t)^{-1}dt$ & $0.4614553162\ldots$ & transcendental over $F(\sqrt e)$\\
$\log\mu$ (Ramanujan--Soldner) & $0.3725074107\ldots$ & transcendental\\
first zero of $\Ci$ & $0.6165054856\ldots$ & transcendental\\
first zero of $Y_0$ & $0.8935769662\ldots$ & transcendental\\
first zero of $Y_1$ & $2.1971413260\ldots$ & transcendental\\
$Y_0(1)/J_0(1)$ & $0.1153387755\ldots$ & transcendental over $F$\\
$\pi Y_0(2)/(2J_0(2))$ & $3.5807469827\ldots$ & algebraically independent of $\gamma$\\
$K_0(1)/I_0(1)$ & $0.3325454430\ldots$ & transcendental over $F$\\
$\delta^{(2)}=-\int_0^\infty e^{-t}\log^2(1+t)\,dt$ & $-0.5319307700\ldots$ & $e,\Gamma''(1),\delta^{(2)}$ algebraically independent\\
$U(\frac13,1,1)\Gamma(\frac13)/{}_1F_1(\frac13;1;1)$ & $1.6848375503\ldots$ & transcendental over $F$\\
positive zero of $U(-\frac12,1,z)$ & $0.1953036228\ldots$ & transcendental\\
$\iint_{u,v>0} e^{-u-v-1/(uv)}\frac{du\,dv}{uv}\Big/{}_0F_2(;1,1;-1)$ & $1.3619952056\ldots$ & transcendental over $F$\\[2pt]
\bottomrule
\end{tabular}
\caption{Examples. Here $F$ is the algebraic closure of the field of ordinary periods.}\label{tab:constants}
\end{table}

\subsection{Inputs and their status}\label{sec:inputs}
All results are conditional, except the quoted Lemma~\ref{eta} and the count in Section~\ref{sec:limits}. We use the arithmetic interpolation framework of OpenAI \cite{I,II} and the comparison rules of Gu \cite{Gu}, in the form listed in
\cite[Section 3]{One}. We cite Gu's first version, 2701.03664v1; his second version renumbers the sections. For coefficients in the field of all ordinary periods we
also use the frames of \cite[Sections 3--7]{Ord}. OpenAI's main theorem in \cite{II}, the transcendence of $\gamma$, has a Lean formalization in OpenAI's release.
The Hexagon record of \cite{Gu} points to a Lean formalization of its main theorem, which we have not examined. We use intermediate statements of these papers,
so neither formalization certifies the arguments here.

\subsection{Related work}
Siegel proved that the nonzero zeros of $J_\nu$ are transcendental for rational $\nu$ \cite{Siegel}, and the Siegel--Shidlovskii theorem governs values of
$E$-functions at algebraic points \cite{Shid,Beukers}. Binyamini, Kiro, Kozma and Pila note that almost nothing is known about $Y_n$ at algebraic points \cite[Section 8]{BKKP}.
Mahler proved that $\frac\pi2Y_0(2)/J_0(2)-\gamma$ is transcendental \cite{Mahler}. Rivoal proved that $\gamma+\log z$, $e^z$ and $\int_0^\infty e^{-t}(t+z)^{-1}dt$ generate a field of
transcendence degree at least two \cite[Theorem 2]{Rivoal}. Krisman eliminates a single constant between two special points and obtains results with at most one exception,
including for the annulus and for the Gompertz function \cite{KrisCE}, and proves independence from $\pi$ at nonreal points by conjugation \cite{Kris}. Powers proved that
at least one of $\Gamma^{(n)}(1)$ and $\delta^{(n)}$ is transcendental \cite{Pow}. Fresán and Jossen predict full independence for the relevant exponential motives
\cite[Chapter 12]{FJ}. For half-integral orders, where Schanuel's conjecture applies, and for cases of the Bessel--Schanuel conjecture of \cite{BKKP} at algebraic arguments see \cite{Bes}. The use of a point and its complex conjugate in Corollary~\ref{gq} follows \cite{Kris} and \cite[Theorem 11]{Bes}. Rapid decay homology, used in Lemma~\ref{int}, goes back to Bloch and Esnault \cite{BE} and Hien \cite{Hien}.

\section{The principle}\label{sec:principle}
Put $\beta=2\pi i$ and $E_1(\alpha)=\Ein(\alpha)-\gamma-\log\alpha$, where $\Ein(x)=\sum_{j\ge1}(-1)^{j-1}x^j/(j\,j!)$.
Changing the branch adds a multiple of $\beta$. The \emph{comparison inputs} are those of Section~\ref{sec:inputs}. We allow two coefficient fields.
\begin{enumerate}
\item[(I)] $F$ is the algebraic closure of $\Q(\pi,\log\alpha:\alpha\in\Qb^\times)$. Assume the comparison inputs.
\item[(II)] $F$ is the algebraic closure of the field of Kontsevich--Zagier periods. Assume in
addition the frames of ordinary periods of \cite[Sections 3--7]{Ord}.
\end{enumerate}
Fix nonzero algebraic numbers $\alpha_1,\dots,\alpha_n$, $\lambda_1,\dots,\lambda_h$ and algebraic $\eta_1,\dots,\eta_m$, with branches. Let
\[
 P=\bigl(-\gamma;\;E_1(\alpha_i);\;e^{-\eta_j};\;M_k\bigr),\qquad
 M_k=\begin{pmatrix}I_0(\lambda_k)&K_0(\lambda_k)\\ I_0'(\lambda_k)&K_0'(\lambda_k)\end{pmatrix},\quad \det M_k=-1/\lambda_k .
\]
We may also fix nonzero algebraic $\alpha_1',\dots,\alpha_p'$ and an integer $M\ge2$, with $M=2$ in case (I), and append to $P$ the coordinates
\[
 \Ein_m(\alpha_j')=\sum_{l\ge1}\frac{(-1)^{l-1}\alpha_j'^{\,l}}{l^m\,l!},\qquad 2\le m\le M .
\]
Finally we may append blocks of two further types.

\emph{Kummer blocks.} For $a\in\Q\setminus\Z$ and $\lambda\in\Qb^\times$ let $y_0(s)={}_1F_1(a;1;\lambda s)$, $y_1(s)=\Gamma(a)U(a,1,\lambda s)$, and append the matrix $(\theta^iy_j(1))_{i,j\le1}$, where $\theta=s\,d/ds$. Its determinant is $-e^{\lambda}$, and we include $e^\lambda$ among the exponentials.

\emph{Bessel blocks of order $q$.} For $q\ge2$ put
\begin{equation}\label{Kq}
 K_q(z)=\int_{(0,\infty)^{q-1}}\exp\Bigl(-u_1-\dots-u_{q-1}-\frac z{u_1\cdots u_{q-1}}\Bigr)\frac{du_1\cdots du_{q-1}}{u_1\cdots u_{q-1}}=\frac1{2\pi i}\int\Gamma(w)^qz^{-w}\,dw .
\end{equation}
Thus $K_2(z)=2K_0(2\sqrt z)$. These functions satisfy $(z\,d/dz)^qy=(-1)^qzy$. Near zero $K_q$ is a polynomial of degree $q-1$ in $-\log z$ over the convergent power series. Let $y_{q-1}=K_q$ and let $y_{j-1}$ be the formal derivative of $y_j$ in $-\log z$. Then $y_0={}_0F_{q-1}(;1,\dots,1;(-1)^qz)$. We append
the matrix $((z\,d/dz)^iy_j)_{i,j<q}$ at $z=(\lambda/q)^q$, $\lambda\in\Qb^\times$. Its determinant is $\pm1$. In case (I) we allow $q\le3$.

The vector $P$ is a point of a variety $X=\A^{1+n}\times\mathbb G_m^m\times\prod_k\{\det M=-1/\lambda_k\}\times\A^{p(M-1)}\times\cdots$, where the further factors are given by the determinants just stated. For $t\in\A^1$ let $T^t$ add $t$ to the first $1+n$
coordinates, fix the exponentials and the values of $\Ein_m$, and replace the second column of each $M_k$ by its sum with $t$ times the first. On the other blocks it is $y_1\mapsto y_1+ty_0$ and $y_j\mapsto\sum_{i\le j}\frac{(qt)^i}{i!}y_{j-i}$, respectively. The functions $-\gamma-\log s$,
$E_1(\alpha s)$, $K_0(\lambda s)$, $\Gamma(a)U(a,1,\lambda s)$ and $K_q((\lambda s/q)^q)$ undergo exactly $T^{-\beta}$ when $s$ makes a positive turn about zero. Let $W$ be the Zariski closure of $P$ over $F$, and call
$\{T^tx:t\in\A^1\}$ a \emph{line} for $x\in X(F)$, also when $T^t$ is not linear in $t$.

\begin{theorem}\label{main}
\begin{enumerate}
\item[(a)] In case (I) or (II), $W$ contains a line.
\item[(b)] Suppose that there are no blocks, so $h=0$, and that $m=1$, $\eta_1\ne0$ and all $\alpha_i,\alpha_j'\in\Q\eta_1$. Then $W$ contains a line on which the coordinate $e^{-\eta_1}$ takes a value outside $\Qb$.
\end{enumerate}
\end{theorem}
If $W$ were stable under $T$, then $\gamma$ would be transcendental over the field generated over $F$ by all $T$-invariant coordinates. We prove the
weaker statement that one line lies in $W$. It is strong enough whenever the image of $W$ in some surface can be controlled.

\section{Consequences for Euler's constant and exponential integrals}\label{sec:cons1}
Let $\cR$ be the ring generated over $F$ by all $e^\alpha,\Ein_m(\alpha),I_0(\alpha),I_0'(\alpha)$ with $\alpha\in\Qb^\times$, where $\Ein_1=\Ein$ and $m\ge1$ in case (II), $m\le2$ in case (I). It contains $J_0(x),J_0'(x)$ at algebraic $x$. For $\eta\in\Qb^\times$ let
$E_\eta=\Qb(e^{r\eta}:r\in\Q)$ and let $\cR_\eta$ be the ring generated by $F$, $E_\eta$ and all $\Ein_m(r\eta)$, $r\in\Q^\times$, with the same range of $m$.

\begin{corollary}\label{gam}
Let $S=\sum_{j=0}^ea_j\gamma^j$ with $e\ge1$.
\begin{enumerate}
\item[(a)] If $a_j\in\cR$ and $a_e\in F^\times e^{\alpha}$ for some $\alpha\in\Qb$, then $S$ is transcendental over $F(u)$ for every $u\in\cR$.
\item[(b)] If $a_j\in\cR_\eta$ and $a_e\in F^\times E_\eta^\times$, then $S$ is transcendental over $F(u)$ and over $E_\eta(u)$ for every $u\in\cR_\eta$.
\end{enumerate}
\end{corollary}
\begin{proof}
Use the coordinates $V_0=-\gamma$, $V_i=E_1(\alpha_i)$. The functions $V_i-V_0$, $Z_j=e^{-\eta_j}$, the values of $\Ein_m$ and the first columns of the $M_k$ are constant on lines, and $\Ein(\alpha_i)=V_i-V_0+\log\alpha_i$. So $u$ is
represented by a function $\hat u$ constant on lines, and $S$ by a function $\hat S$ that is a polynomial in $t$ of degree $e$, since its leading coefficient vanishes nowhere. In (b) replace
$\eta$ by a rational multiple so that only one $Z$ occurs. Denominators are in $\Qb[Z]$ and are nonzero on the line of Theorem~\ref{main}(b). The closure $C$ over $F$ of the
image of $W$ under $(\hat u,\hat S)$ is irreducible and contains a line $\{\bar u\}\times\A^1$. Hence $C$ is the plane, or $C=\{\bar u\}\times\A^1$ with $u=\bar u\in F$. In both cases $S$ is transcendental over
$F(u)$.

For $E_\eta$, suppose $f(S,u)=0$ with $f\in E_\eta[U][t]$ nonzero. If $u$ is transcendental over $E_\eta$ take $f$ irreducible of positive degree in $t$, otherwise take
$f\in E_\eta[t]$. Its $t$-coefficients generate the unit ideal of $E_\eta[U]$. Only finitely many $e^{r\eta}$ occur. Replacing $\eta$ by a smaller multiple, we may take all coefficients in $\Qb(Z)$, also those of the unit ideal identity.
The function $f(\hat S,\hat u)$ vanishes on $W$, hence on the line of Theorem~\ref{main}(b). There $Z=\zeta\notin\Qb$ and $\hat u=\bar u$ are constant and $\hat S$ is not. So all coefficients of $f$ vanish at $(\zeta,\bar u)$. This
contradicts the unit ideal identity over $\Qb(Z)$, whose denominators do not vanish at $\zeta$.
\end{proof}

\begin{corollary}\label{values}
Let $\alpha,x\in\Qb^\times$.
\begin{enumerate}
\item[(i)] $E_1(\alpha)$ is transcendental over $F(e^\alpha)$.
\item[(ii)] $e^{ix},\Ci(x),\Si(x)$ are algebraically independent over $\Q$, and so are $e^\alpha,\gamma,\Ein(\alpha)$.
\item[(iii)] If $G\in F[X_1,\dots,X_n]$ has positive degree and top form nonzero at $(1,\dots,1)$, then $G(E_1(\alpha_1),\dots,E_1(\alpha_n))$ is transcendental over $F(u)$ for all $u\in\cR$.
\item[(iv)] In case (II), $\Gamma^{(n)}(r)$ is transcendental over $F(u)$ for $n\ge1$, $r\in\Q\setminus\Z_{\le0}$ and $u\in\cR$.
\item[(v)] Let $R\in\Qb(t)$, let $a\in\Qb$ not be a pole, and integrate along a path from $a$ to $\infty$ avoiding the poles with $\operatorname{Re}(\alpha t)\to+\infty$ linearly. Put
$I=\int_a^\infty e^{-\alpha t}R(t)\,dt$ and $r_\rho=\Res_{t=\rho}e^{-\alpha(t-\rho)}R(t)dt$. If all $r_\rho$ vanish then $I\in\Qb e^{-\alpha a}$. If exactly one is nonzero, or if some are nonzero and $\alpha a$ and the corresponding
$\alpha\rho$ lie in $\Q\eta$, then $I$ is transcendental over $F(u)$ for all $u\in\cR$ in the first case, and over $F(u)$ and $E_\eta(u)$ for all $u\in\cR_\eta$ in the second.
\item[(vi)] $\pi,\Ci(x),\Si(x)$ are algebraically independent if and only if $\pi,\Si(x)$ are. This holds for all $x$ with at most one exception up to sign.
\item[(vii)] $e^x,\mathrm{Ei}(x),E_1(x)$ are algebraically independent over $\Q$ on branches with $\mathrm{Ei}(x)+E_1(x)=2\,\mathrm{Shi}(x)$, in particular for $x>0$ and the principal value of $\mathrm{Ei}$. On every branch so are $e^x,\mathrm{Chi}(x),\mathrm{Shi}(x)$. In particular $e$, $\mathrm{li}(e)$ and $\delta^{(1)}=eE_1(1)$ are.
\end{enumerate}
\end{corollary}
\begin{proof}
Since $\log\alpha\in F$ we have $E_1(\alpha)\in-\gamma+\cR$. This gives (i) and (iii). Up to rational multiples of $\pi i$,
$\Ci(x)=\gamma+\log x-\tfrac12(\Ein(ix)+\Ein(-ix))$ and $2i\Si(x)=\Ein(ix)-\Ein(-ix)$. By Corollary~\ref{gam}(b) with $\eta=ix$ the number $\Ci(x)$ is transcendental over $E_\eta(\Si(x))$. The values $\Ein(\pm ix)$ are independent over all
exponentials of algebraic numbers \cite[Lemma 3.1]{Kris}, so $e^{ix},\Si(x)$ are independent. The second triple is similar. In (iv), $\Gamma^{(n)}(r)/\Gamma(r)$ is a polynomial in $\gamma$ over $F$ with leading coefficient
$(-1)^n$ \cite[Section 11]{Ord}. In (v), partial fractions give $I=q\,e^{-\alpha a}+\sum r_\rho e^{-\alpha\rho}E_1(\alpha(a-\rho))$ with $q\in\Qb$. The coefficient of $\gamma$ is $-\sum r_\rho e^{-\alpha\rho}$, nonzero by
Lindemann--Weierstrass \cite[Theorem 1.4]{Baker}. For example $\int_0^\infty e^{-t}(1+xt)^{-1}dt=x^{-1}e^{1/x}E_1(1/x)$ for $x>0$.

For (vi), $\Ci(x)$ is transcendental over $F(\Si(x))$ by Corollary~\ref{gam}(a), which gives the equivalence. If $y\ne\pm x$ and both $\Si(x)$ and $\Si(y)$ were algebraic over $\Q(\pi)$, they would be algebraically dependent over $\Qb$. But
$2i\Si(x)=\Ein(ix)-\Ein(-ix)$, and the values of $\Ein$ at the four distinct points $\pm ix,\pm iy$ are algebraically independent \cite[Lemma 3.1]{Kris}.

For (vii) put $u=2\,\mathrm{Shi}(x)=\Ein(x)-\Ein(-x)$. By Corollary~\ref{gam}(b) with $\eta=x$ the number $\mathrm{Ei}(x)=\gamma+\log x-\Ein(-x)$ is transcendental over $E_x(u)$, and so is $\mathrm{Chi}(x)=\mathrm{Ei}(x)-\mathrm{Shi}(x)$, up to a multiple of $\pi i$ that depends on the branch and does not matter. The numbers $e^x,u$ are independent as before. For $x<0$ the real principal values are $-E_1(-x)$ and $-\mathrm{Ei}(-x)$, which is the case $-x>0$.
\end{proof}

\begin{corollary}[Zeros]\label{zeros}
On any branch, every nonzero complex zero of $E_1$, $\mathrm{Ei}$, $\Ci$ and $\mathrm{Chi}$ is transcendental. In particular the logarithm of the Ramanujan--Soldner constant,
$\log\mu=0.37250741078\ldots$, the unique positive zero of $\mathrm{Ei}$, is transcendental, and so are the zeros $0.61650548562\ldots$ and $3.38418042255\ldots$ of $\Ci$ and the zero
$0.52382257138\ldots$ of $\mathrm{Chi}$.
\end{corollary}
\begin{proof}
Let $x\in\Qb^\times$. On every branch $\mathrm{Ei}(x)$ differs from $-E_1(-x)$ by an integral multiple of $\pi i$, and $\mathrm{Chi}(x)$ is $\gamma+\log x-\tfrac12(\Ein(-x)+\Ein(x))$ up to such a multiple. Corollary~\ref{values}(i) and (ii), and the
argument for $\Ci$, show that these numbers are not in $F$, so they are not zero.
\end{proof}
The same argument applies to every equation that is monic in one of these functions. If $x\in\Qb^\times$, then $E_1(x)-g$ is not zero for any $g\in\cR$. So the solution $0.26473701045\ldots$ of $E_1(x)=1$ is transcendental. Another example is the point $1.34715525106\ldots$ at which $e^{-x}\mathrm{Ei}(x)$ attains its maximum on $(0,\infty)$, since there $\mathrm{Ei}(x)=e^x/x$.
The constant $\mu=e^{\log\mu}$ itself is one storey higher in the tower. Its transcendence would need $\mathrm{li}(\alpha)=\mathrm{Ei}(\log\alpha)\ne0$ at algebraic $\alpha$, a value at the transcendental point $\log\alpha$, and is not reached.

\begin{corollary}[Generalized Euler--Gompertz constants]\label{pow}
For $n\ge1$ put $\gamma^{(n)}=(-1)^n\Gamma^{(n)}(1)$, $\eta^{(n)}=n!\Ein_n(1)$, $\tilde\eta^{(n)}=n!\Ein_n(-1)$ and
\[
 \delta^{(n)}=(-1)^{n+1}\int_0^\infty e^{-t}\log^n(1+t)\,dt,\qquad \tilde\delta^{(n)}=e\bigl(\tilde\eta^{(n)}-\gamma^{(n)}\bigr).
\]
Use case (II) if $n\ge3$. Case (I) suffices for $n\le2$.
\begin{enumerate}
\item[(i)] $\delta^{(n)}$ and $\tilde\delta^{(n)}$ are transcendental over $F(u)$ for every $u\in\cR$, for instance over $F(e)$ and over $F(\eta^{(n)})$.
\item[(ii)] $\gamma^{(n)}$ and $\delta^{(n)}$ are algebraically independent over $\Q$, and so are $\gamma^{(n)}$ and $\tilde\delta^{(n)}$.
\item[(iii)] For $\alpha\in\Qb^\times$ the number $\int_1^\infty e^{-\alpha t}(\log t)^{n-1}\,dt/t$ is transcendental over $F(u)$ for every $u\in\cR$.
\end{enumerate}
\end{corollary}
\begin{proof}
Powers \cite[(9)]{Pow} gives $\delta^{(n)}=e(\eta^{(n)}-\gamma^{(n)})$. From $\Gamma(1+s)=\exp\bigl(-\gamma s+\sum_{k\ge2}(-1)^k\zeta(k)s^k/k\bigr)$,
$\gamma^{(n)}=\gamma^n+\sum_{j<n}p_j\gamma^j$ with $p_j\in\Q[\zeta(2),\dots,\zeta(n)]\subset F$. For $n\le2$ only $\zeta(2)=\pi^2/6$ occurs. Thus $\delta^{(n)}$ is a polynomial of
degree $n$ in $\gamma$ over $\cR_1$ with leading coefficient $-e$, and Corollary~\ref{gam}(a) gives (i). The same holds for $\tilde\delta^{(n)}$.

For (ii) suppose $R(\gamma^{(n)},\delta^{(n)})=0$ with $R\in\Qb[X,Y]$ nonzero of total degree $D$ and top form $R_D$. Put $u=\eta^{(n)}\in\cR_1$ and
$S=R\bigl(\gamma^{(n)},e(u-\gamma^{(n)})\bigr)$. As a polynomial in $\gamma$ it has degree $nD\ge1$, coefficients in $\cR_1$ and leading coefficient
$R_D(1,-e)$. This is a nonzero element of $E_1$, since $e$ is transcendental. Corollary~\ref{gam}(b) with $\eta=1$ shows $S\ne0$, a contradiction.
The tilde case uses $\tilde\eta^{(n)}\in\cR_1$.

For (iii), the value is $\pi_n(-\gamma-\log\alpha)+(-1)^{n-1}(n-1)!\Ein_n(\alpha)$ by \eqref{eq6} below, where $\pi_n(U)=U^n/n+\dots$ has coefficients
in $\Q[\zeta(2),\dots,\zeta(n)]$. Apply Corollary~\ref{gam}(a).
\end{proof}
Powers proved that the $\eta^{(n)}$ are algebraically independent and that at least one number of each pair $\{\gamma^{(n)},\delta^{(n)}\}$ is transcendental \cite[Theorem 2 and Corollary 1]{Pow}.
For $n=1$, (ii) is Gu's theorem \cite{Gu}. Corollary~\ref{pairs} extends (ii). The first values are $\delta^{(2)}=-0.53193077006\ldots$, $\delta^{(3)}=0.58068195083\ldots$ and
$\tilde\delta^{(1)}=-e\,\mathrm{Ei}(1)$.

For $x\in\Qb$ outside $(-\infty,0]$ put $\delta^{(n)}(x)=(-1)^{n+1}\int_0^\infty e^{-t}\log^n(1+xt)\,dt$, so that $\delta^{(n)}(1)=\delta^{(n)}$ and $\delta^{(1)}(x)=x\int_0^\infty e^{-t}(1+xt)^{-1}dt$.

\begin{corollary}[Pairs]\label{pairs}
Let $\eta\in\Qb^\times$, and let $S_1,S_2$ be polynomials in $\gamma$ over $\cR_\eta$ of degrees $n_1,n_2\ge1$ with leading coefficients $\epsilon_1,\epsilon_2\in E_\eta^\times$. If $\epsilon_1^{\,n_2}\epsilon_2^{\,-n_1}$ is transcendental, then $S_1,S_2$ are algebraically independent over $\Q$. In particular the following pairs are
algebraically independent, in case (I) if all indices are at most $2$ and in case (II) in general.
\begin{enumerate}
\item[(i)] $\gamma^{(n)}$ and $\delta^{(m)}(x)$, for all $m,n\ge1$ and all $x$.
\item[(ii)] $\delta^{(n)}(x)$ and $\delta^{(m)}(y)$, if $y\in\Q^\times x$ and $my\ne nx$. This covers $\delta^{(n)},\delta^{(m)}$ for $n\ne m$, and $\delta^{(n)}(x),\delta^{(n)}(y)$ for distinct positive rational $x,y$.
\end{enumerate}
\end{corollary}
\begin{proof}
Let $R\in\Qb[X,Y]$ be nonconstant and $S=R(S_1,S_2)$. Among the monomials $X^iY^j$ of $R$ consider those with $in_1+jn_2=e$ maximal. Then $e\ge1$, and the coefficient of $\gamma^e$ in $S$ is $\sum c_{ij}\epsilon_1^i\epsilon_2^j$ over these. With $g=\gcd(n_1,n_2)$ the pairs $(i,j)$
differ by multiples of $(n_2/g,-n_1/g)$. So the sum is a monomial in $\epsilon_1,\epsilon_2$ times a nonzero Laurent polynomial over $\Qb$ in $\tau=\epsilon_1^{n_2/g}\epsilon_2^{-n_1/g}$. As $\tau$ is transcendental it is not zero, and it lies in $E_\eta^\times$. By Corollary~\ref{gam}(b) $S$ is transcendental. In particular $S\ne0$.

Put $\alpha=1/x$. Substitution and integration by parts give
\[
 \delta^{(n)}(x)=(-1)^{n+1}n\,e^{\alpha}\int_1^\infty e^{-\alpha t}(\log t)^{n-1}\,\frac{dt}t .
\]
By the formula in the proof of Corollary~\ref{pow}(iii) this is a polynomial in $\gamma$ of degree $n$ over $\cR_\alpha$ with leading coefficient $-e^{1/x}$. That of $\gamma^{(n)}$ is $1$.
In (i) the quotient in question is $\pm e^{-n/x}$, and in (ii) it is $\pm e^{m/x-n/y}$. Use the theorem of Hermite and Lindemann.
\end{proof}

\begin{lemma}[Shidlovskii]\label{eta}
For $\alpha\in\Qb^\times$ and $n\ge1$ the numbers $e^\alpha,\Ein_1(\alpha),\dots,\Ein_n(\alpha)$ are algebraically independent over $\Q$.
\end{lemma}
\begin{proof}
The functions $w_m(z)=1+\sum_{k\ge1}z^k/(k^mk!)$ satisfy $w_0(z)=e^z$ and $w_m(-\alpha)=1-\Ein_m(\alpha)$ for $m\ge1$. Their values $w_0(z),\dots,w_n(z)$ at $z\in\Qb^\times$ are algebraically independent \cite[Ch.~7, \S1, Theorem~1]{Shid}.
\end{proof}
Powers applied this theorem at $\alpha=\pm1$ \cite[Theorems~2 and~4]{Pow}.

\begin{corollary}[Triples]\label{triples}
For every $n\ge1$ the numbers $e,\Gamma^{(n)}(1),\delta^{(n)}$ are algebraically independent over $\Q$, and so are $e,\Gamma^{(n)}(1),\tilde\delta^{(n)}$. Case (I) suffices for $n\le2$.
\end{corollary}
\begin{proof}
Put $u=\eta^{(n)}=n!\Ein_n(1)$. By Lemma~\ref{eta} $e,u$ are algebraically independent. The number $\gamma^{(n)}$ is a monic polynomial in $\gamma$ over $F$, so it is transcendental over $E_1(u)$ by Corollary~\ref{gam}(b) with $\eta=1$. Hence $e,u,\gamma^{(n)}$ are algebraically independent, and $\delta^{(n)}=e(u-\gamma^{(n)})$. For the second triple take $u=\tilde\eta^{(n)}=n!\Ein_n(-1)$.
\end{proof}
For $n=1$ the first triple is the theorem of \cite{Triple}.

The next statement uses one more input, Schanuel's conjecture, for which OpenAI released a proof \cite{OAI}.
\begin{corollary}\label{four}
Assume Schanuel's conjecture in addition. For all $\alpha\in\Qb^\times$ with at most two exceptions, $e^\alpha,\pi,\gamma,\Ein(\alpha)$ are algebraically independent over $\Q$. The set of exceptions is stable under complex conjugation. So if some nonreal $\alpha$ is an exception, then no real number is, and $e,\pi,\gamma,\delta^{(1)}$ are algebraically independent.
\end{corollary}
\begin{proof}
Let $\mathcal E$ be the algebraic closure of the field generated by all $e^\alpha$, $\alpha\in\Qb$. The numbers $\Ein(\alpha)$, $\alpha\in\Qb^\times$, are algebraically independent over $\mathcal E$ \cite[Lemma 3.1]{Kris}. So at most $\trdeg_{\mathcal E}\mathcal E(\pi,\gamma)\le2$ of them are algebraic over $\mathcal E(\pi,\gamma)$. For the other $\alpha$ it suffices that
$e^\alpha,\pi,\gamma$ are independent. Schanuel's conjecture for $\alpha,\pi i$ gives this for $e^\alpha,\pi$, and $\gamma$ is transcendental over $F(e^\alpha)$ by Corollary~\ref{gam}(a). The field $\mathcal E(\pi,\gamma)$ is stable under conjugation, and $\overline{\Ein(\alpha)}=\Ein(\bar\alpha)$. Finally $\delta^{(1)}=e(\Ein(1)-\gamma)$.
\end{proof}

\section{Consequences for Bessel and Kummer functions}\label{sec:cons2}
\begin{corollary}[Bessel functions]\label{bes}
Let $\lambda,x\in\Qb^\times$, on any branches.
\begin{enumerate}
\item[(i)] Let $(a,b)\in F^2$ be nonzero and $c\in F$. Then $aK_0(\lambda)+bK_0'(\lambda)\ne c\,\bigl(aI_0(\lambda)+bI_0'(\lambda)\bigr)$.
\item[(ii)] $K_0(\lambda)/I_0(\lambda)$, $K_1(\lambda)/K_0(\lambda)$, $Y_0(x)/J_0(x)$ and $Y_1(x)/Y_0(x)$ are transcendental over $F$.
\item[(iii)] Let $n\in\Z$, $c_1,c_2\in F$, $c_2\ne0$. All nonzero zeros of $c_1J_n+c_2Y_n$, on any branch, are transcendental. In particular this holds for $Y_n$.
\item[(iv)] $K_0(\lambda)$ and $K_0'(\lambda)$ are algebraically independent over $F$, unless $aK_0(\lambda)+bK_0'(\lambda)=1$ for some $a,b\in F$. In that case the transcendence degree is one.
\end{enumerate}
\end{corollary}
\begin{proof}
Write $I,I',K,K'$ for the coordinates of $M$. On a line the second column is $(K+tI,K'+tI')$.

(i) If equality holds at $P$, it holds on a line in $W$. The coefficient of $t$ gives $aI+bI'=0$, and then $aK+bK'=0$. Thus $(a,b)M=0$, contrary to $\det M\ne0$.

(ii) Here $I_0(\lambda)\ne0$ and $J_0(x)\neq0$ by Siegel \cite{Siegel}, and $K_0(\lambda)\ne0$, $Y_0(x)\ne0$ by (i). The first two assertions are (i) with $(a,b)=(1,0)$ and with $c=0$. Use $I_0(ix)=J_0(x)$ and $K_0(ix)=-\tfrac{\pi i}2\bigl(J_0(x)-iY_0(x)\bigr)$, and the
derivatives of these identities. They write $Y_0(x),Y_0'(x)$ as one and the same combination over $\Q(i,\pi)$ of the two columns of $M$, with a nonzero coefficient on the second. A relation $aY_0+bY_0'=c(aJ_0+bJ_0')$ is therefore of the type in (i).

(iii) At a nonzero algebraic $x$ there are $p,q\in\Qb$, not both zero, with $J_n=pJ_0+qJ_0'$ and $Y_n=pY_0+qY_0'$ at $x$. They come from the contiguity relations. They are not both zero, as $J_n,Y_n$ have no common zero. Apply the last remark.

(iv) The closure over $F$ of the image of $W$ under $(K,K')$ is irreducible and contains a line with direction $(I,I')\ne0$. It is the plane or a line $aX+bY=c$. Here $c\ne0$ by (i).
\end{proof}
For real algebraic $x>0$ part (ii) says that the phase quotient $Y_0(x)/J_0(x)$ is never an ordinary period. Mahler proved that $\frac{\pi Y_0(2)}{2J_0(2)}-\gamma$ is transcendental \cite{Mahler}. Krisman shows that the Dirichlet Laplacian of an annulus with algebraic radius has at most one algebraic eigenvalue \cite[Theorem 1.4]{KrisCE}. Subtracting $\gamma$ brings the
number into the field of values of $E$-functions. Here it need not be subtracted. Siegel's theorem covers the zeros of $J_n$. In (i) the two linear forms must be the same. For $aK_0+bK_0'=cI_0+dI_0'$ with $ad\ne bc$ the variety $\{\det M=-1/\lambda\}$ contains lines satisfying the relation, so the
principle alone does not exclude it.

\begin{corollary}\label{gq}
Let $x\in\Qb^\times$ and $Q(x)=\pi Y_0(x)/(2J_0(x))$. Then $\gamma$ and $Q(x)$ are algebraically independent over $F$, unless $\gamma-Q(x)\in F$. If $|x|=2$, they are algebraically independent over $\Q$. In particular this holds for $\gamma$ and $Q(2)=3.5807469827\ldots$.
\end{corollary}
\begin{proof}
Write $J=J_0(x)$ and $Y=\frac\pi2Y_0(x)$. On a line $\gamma$ becomes $\gamma-t$, and $J,Y$ become $J,Y-tJ$, by the formula for $K_0(ix)$ above. Let $R\in F[A,B]$ be irreducible with $R(\gamma,Y/J)=0$. Its degree $e$ in $B$ is positive, as $\gamma\notin F$. The polynomial $J^eR(A,B/J)$ vanishes at $(\gamma,Y)$, hence on a line. If $J=0$ there, then $Y\neq0$ by the determinant, and the leading coefficient of $R$ in $B$
vanishes at all $\gamma-t$, which is impossible. If $J\ne0$, the curve $R=0$ contains a line $A-B=c$. So $R$ is a multiple of $A-B-c$ and $\gamma-Q(x)=c\in F$.

If $\gamma,Q(x)$ are dependent over $\Q$, take $R$ over $\Qb$. Then $c\in\Qb$. By the series for $Y_0$ we have $c=-\log(x/2)-T(x)$ with $T=S_0/J_0$ and $S_0$ an even $E$-function with rational coefficients \cite[(4.1)]{KrisCE}. If $|x|=2$, the logarithm is purely imaginary, and adding the complex conjugate gives $T(x)+T(\bar x)\in\Qb$. This contradicts the algebraic independence of $J_0,J_0',S_0$ at $x,\bar x$, or at $x$ if $\bar x=\pm x$
\cite[Proposition 4.1]{KrisCE}.
\end{proof}
Mahler's theorem gives the transcendence of $\gamma-Q(2)$ \cite{Mahler}.

Let $\mathbf M(a,c,z)={}_1F_1(a;c;z)/\Gamma(c)$, which is entire in $c$.
\begin{corollary}[Kummer functions]\label{kum}
Let $a\in\Q\setminus\Z$, $c\in\Z$ and $c_1,c_2\in F$ with $c_1\ne0$. On every branch all nonzero zeros of $c_1\Gamma(a)U(a,c,z)+c_2\mathbf M(a,c,z)$ are transcendental. In particular this holds for $U(a,c,z)$ and for the Whittaker functions $W_{\kappa,\mu}(z)$ with
$2\mu\in\Z$ and $\mu-\kappa+\frac12\in\Q\setminus\Z$. For $z\in\Qb^\times$ the quotient $\Gamma(a)U(a,c,z)/\mathbf M(a,c,z)$ is transcendental over $F$.
\end{corollary}
\begin{proof}
Let $z\in\Qb^\times$ and use the Kummer block for $a-c+1$ with $\lambda=z$. Differentiation takes the pair $\mathbf M(a,c,\cdot),\Gamma(a)U(a,c,\cdot)$ to $a\mathbf M(a+1,c+1,\cdot),-\Gamma(a+1)U(a+1,c+1,\cdot)$ \cite[13.3.15, 13.3.22]{DLMF}, and by Kummer's equation this is invertible, as $a$ is not an integer. Hence there
are $p,q\in\Qb$ and $\rho_0,\rho_1\in\Q^\times$ such that, at $s=1$,
\[
 \mathbf M(a,c,z)=\rho_0(py_0+q\theta y_0),\qquad \Gamma(a)U(a,c,z)=\rho_1(py_1+q\theta y_1).
\] They are not both zero, since the two functions have no common zero. Suppose $c_1\rho_1(py_1+q\theta y_1)+c_2\rho_0(py_0+q\theta y_0)=0$ at $P$.
Then this holds on a line in $W$. The coefficient of $t$ gives $py_0+q\theta y_0=0$, and then $py_1+q\theta y_1=0$. This contradicts the determinant. Finally $\mathbf M(a,c,z)\ne0$ by the Siegel--Shidlovskii theorem in the form of \cite{Beukers}, since Kummer's equation is irreducible here.
The Whittaker function is $e^{-z/2}z^{\mu+1/2}U(\mu-\kappa+\frac12,1+2\mu,z)$.
\end{proof}

\begin{corollary}\label{dich}
Let $a\in\Q$ and $c\in\Z$. If $a$ or $a-c+1$ is an integer $\le0$, then $U(a,c,z)$ is a power of $z$ times a polynomial over $\Q$, and its zeros are algebraic. In all other cases every nonzero zero of $U(a,c,z)$, on every branch, is transcendental.
\end{corollary}
\begin{proof}
The first case follows from $U(a,c,z)=z^{1-c}U(a-c+1,2-c,z)$ \cite[13.2.7, 13.2.40]{DLMF}. By the same identity and Corollary~\ref{kum} it remains to treat integers $a\ge1$, $c\ge1$ with $a\ge c$. Let $z\in\Qb^\times$. By \cite[13.2.9]{DLMF}
$U(a,c,z)=\rho\,\mathbf M(a,c,z)(\gamma+\log z)+g$ with $\rho\in\Q^\times$, where $g$ is the value of a Laurent series over $\Q$. Moreover $\mathbf M(a,c,z)=e^zp(z)$ with $p\in\Q[z]$, by Kummer's transformation. Since $U(a,c,z)$ is a combination of $e^zE_1(z)$ and $1$ over $\Q(z)$, we have $g\in\cR$. If $p(z)\ne0$, then $U(a,c,z)$ is transcendental over $F$ by Corollary~\ref{gam}(a). If $p(z)=0$,
then $U(a,c,z)\ne0$, as the two solutions have no common zero.
\end{proof}
For $a=\frac12$, $c=1$ Corollary~\ref{kum} is the case of $K_0$. For $\mu=\frac12$ it concerns the hydrogen atom. The decaying radial $s$-wave at energy $-1/(2\kappa^2)$ is $W_{\kappa,1/2}(2r/\kappa)$ in atomic units. If $\kappa$ is rational and not an integer, every radius at which it vanishes is transcendental. For $\kappa=\frac32$ the only positive zero in $z=2r/\kappa$
is $0.8427052052\ldots$.

\begin{corollary}[Multiple Bessel integrals]\label{hyp}
Let $q\ge2$, and use case (II) if $q\ge4$. Let $c_0,\dots,c_{q-1}\in F$ with $c_{q-1}\ne0$. On every branch all nonzero zeros of $\sum c_jy_j(z)$ are transcendental. In particular this holds for $K_q$, and $K_q(z)/{}_0F_{q-1}(;1,\dots,1;(-1)^qz)$ is transcendental over $F$ for $z\in\Qb^\times$.
\end{corollary}
\begin{proof}
Suppose $\sum c_jy_j=0$ at an algebraic $z\ne0$, and write $z=(\lambda/q)^q$. The relation holds on a line in $W$. Let $r_j$ be the entry of the first row in column $j$ at a base point of this line. The coefficient of $t^{q-1}$ is a nonzero multiple of $c_{q-1}r_0$, so $r_0=0$. Descending through the powers of $t$ gives $r_1=\dots=r_{q-1}=0$, against the determinant.
For the quotient use that $y_0(z)\ne0$ by \cite{Beukers}, since the equation is irreducible, and take $c_{q-1}=1$, $c_0=-c$.
\end{proof}
The condition $c_{q-1}\ne0$ is needed in this proof. For a combination of $y_0,\dots,y_j$ with $1\le j<q-1$ the same argument only gives a line on which $r_0=\dots=r_j=0$, which the determinant allows.

\section{Systems and monodromy}
\paragraph{Labels.} A label is a polynomial in $V_0,\dots,V_n$, $Z^{\pm1}$, the entries of the matrices $M_k$, and $B$, where $V_i$ and the second columns have weight one and are homogenized with $B$. The turn acts by $T\colon V_i\mapsto V_i+B$, and by adding $B$ times the first column of $M_k$ to the second. In the further blocks $y_j$ has weight $j$, and $T$ acts as described in Section~\ref{sec:principle} with $t=B$.
For $s$ on the universal cover of $\C^\times$ let the coordinates be
\[
 -\gamma-\log s,\quad E_1(\alpha_is),\quad e^{-\eta_js},\quad \begin{pmatrix}I_0(\lambda_ks)&K_0(\lambda_ks)\\I_0'(\lambda_ks)&K_0'(\lambda_ks)\end{pmatrix}.\]
They specialize to $P$ at $s=1$. Each has a first order system $sf'=(A_0+A_1s)f$. For the Bessel block, $f=(I_0(\lambda s),I_0'(\lambda s))$ gives
\[
 A_0=\begin{pmatrix}0&0\\0&-1\end{pmatrix},\qquad A_1=\lambda\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
For a logarithmic coordinate at $\alpha'$ use the kernel
\[
 F_a(s)=\int_1^\infty e^{-\alpha'st}\,t^{a-1}\,dt,\qquad a^M=0 .
\]
It satisfies $sF_a'=-aF_a-e^{-\alpha's}$, and $G_a=e^{aU}/H(a)$ with $U=-\gamma-\log(\alpha's)$ solves the homogeneous equation. Here $H(a)=e^{-\gamma a}/\Gamma(1+a)=\exp(-\sum_{k\ge2}(-1)^k\zeta(k)a^k/k)$. Expanding $\Gamma(a,s)$ gives
\begin{equation}\label{eq6}
 F_a=\frac{G_a-1}a+\sum_{k\ge0}(-a)^k\Ein_{k+1}(\alpha's),\end{equation}
so the coefficient of $a^{m-1}$ is $\pi_m(U)/(m-1)!+(-1)^{m-1}\Ein_m(\alpha's)$, with $\pi_m(U)=(m-1)!\,[a^{m-1}]\,(e^{aU}/H(a)-1)/a$. The coefficients of $a^m$ in $1/H(a)$ involve only $\zeta(2),\dots,\zeta(m)$, and $\zeta(2)=-\beta^2/24$. A turn sends $G_a$ to $e^{-a\beta}G_a$ and $F_a$ to
$F_a+\frac{e^{-a\beta}-1}aG_a$. In the basis of coefficients of $G_a$ and $F_a$, normalized by powers of $\beta$, this is a rational unipotent matrix. The values of $\Ein_m$ are invariant. On the coordinates of $P$ this is $T^{-\beta}$.

For a Kummer block, $f=(y,\theta y)$ has
\[
 A_0=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad A_1=\lambda\begin{pmatrix}0&0\\a&1\end{pmatrix},
\]
where $A_1$ is diagonalizable with eigenvalues $0,\lambda$. For a Bessel block of order $q$ and $z=(\lambda s/q)^q$, take $f_i=(\lambda s)^{-i}\theta^iy$, $i<q$. Then $sf_i'=-if_i+\lambda sf_{i+1}$ for $i<q-1$ and $sf_{q-1}'=-(q-1)f_{q-1}+(-1)^q\lambda sf_0$, so the eigenvalues of $A_1$ are the $q$ numbers $\lambda e^{\pi i(2j+q)/q}$.
Here $\theta=q\,z\,d/dz$, which changes the matrix of the block only by algebraic factors in the rows.

For labels of degree at most $d$ take tensor products of symmetric powers, with separate powers for the two rows of each $M_k$. We obtain a matrix $\cF(s)$ whose columns are indexed by labels, with $s\cF'=(A_0+A_1s)\cF$ and $A_1$
diagonalizable. A rational functional $\pi$ on rows gives the value of the label. Let
\begin{equation}\label{eq2}
 Y=\frac1\beta\int_He^{sx}\cF(s)\frac{ds}s,\qquad v=\frac1\beta\int_He^{sx}\pi\cF(s)\frac{ds}{s(s-1)},\end{equation}
where $x$ is large and positive and $H$ is a Hankel contour about the negative axis that encloses $0$ and $1$. Then
\begin{equation}\label{eq3}
 (x+A_1)Y'=-A_0Y,\qquad v'=v+\pi Y.\end{equation}
These are the compact columns. Moving $H$ across $s=1$ gives the sectorial ones. They differ by the residue at $1$, so the exponential coefficient of a label is its value at $P$. A positive turn in $x$ turns $H$ the other way.
Hence the coefficient on turn $k$ is the value of the label at $T^{k\beta}P$. This is the only way in which the geometry of $T$ enters.

\begin{lemma}\label{int}
Continuation of the compact columns along a loop avoiding the eigenvalues of $-A_1$ is a rational matrix on labels normalized by $B$, and is integral in a fixed commensurable lattice. It preserves the span of labels of degree at most $d$ and the exponent of $Z$. It
involves no multiple of $(0,e^x)$. If there are no blocks it is unipotent and lowers the degree in $V$.
\end{lemma}
\begin{proof}
The columns of $\cF$ span a local system on $\C^\times$. Near infinity it has a growth filtration with exponentials $e^{-\rho s}$, where $-\rho$ runs through the eigenvalues of $A_1$. We check that it is split over $\Z$ in a suitable lattice. For $E_1(\alpha s)$ use on each sector the
branch with $|\arg(\alpha s)|<\pi$, which differs from the label by an integral multiple of $\beta$ and is $e^{-\alpha s}$ times a function of moderate growth. For the Bessel block put $\kappa_j(s)=K_0(\lambda se^{ij\pi})/\beta$. From $K_0(ze^{i\pi})=K_0(z)-\tfrac\beta2I_0(z)$ one gets
$\kappa_{j+1}=2\kappa_j-\kappa_{j-1}$. The lattice $\Z\kappa_0+\Z\kappa_1$ is thus stable under turns. It contains $I_0=2(\kappa_0-\kappa_1)$. On each sector it is split by two consecutive $\kappa_j$, which are $e^{\mp\lambda s}$ times functions of moderate growth in
sectors of opening larger than $\pi$. For a logarithmic kernel, $F_a$ is $e^{-\alpha's}$ times a function of moderate growth on $|\arg(\alpha's)|<\pi$, and $G_a$ has moderate growth. Products of these bases split the filtration on tensor powers.

For a Bessel block of order $q$ let $g_j(s)=\beta^{1-q}K_q(ze^{2\pi ij})$. The turn $\sigma$ of $z$ satisfies $(\sigma-1)^q=0$, so the span of $g_0,\dots,g_{q-1}$ over $\Z$ is stable under turns, and it contains $(1-\sigma)^{q-1}g_0=y_0$. The function $K_q(z)$ is $e^{-qz^{1/q}}$ times a function of
moderate growth on $|\arg z|<(q+1)\pi$ \cite[Section 5.7, Theorem 5]{Luke}. So $q$ consecutive $g_j$ split the filtration on a sector of width $4\pi$ in $\arg z$, and such sectors cover all directions.

For a Kummer block put $\omega=e^{2\pi ia}$, $\phi_1=\Gamma(a)U(a,1,\lambda s)$ and $\phi_2=\Gamma(1-a)e^{\lambda s}U(1-a,1,e^{\pi i}\lambda s)$. By \cite[13.2.41]{DLMF}
\[
 \beta y_0=(1-\omega^{-1})(\phi_1-\phi_2).
\]
The span $\Lambda$ of $\phi_1/\beta,\phi_2/\beta$ over $\Z[\omega]$ contains $y_0$, and a turn subtracts $y_0$ from both generators. So $\Lambda$ is stable. On the sector $-\frac{3\pi}2<\arg(\lambda s)<\frac\pi2$ the functions $\phi_1$ and $e^{-\lambda s}\phi_2$ have moderate growth, so these generators split the filtration there. The function $\phi_2'=\Gamma(1-a)e^{\lambda s}U(1-a,1,e^{-\pi i}\lambda s)$ equals $\omega^{-1}\phi_2+(1-\omega^{-1})\phi_1$.
So $\phi_1/\beta,\phi_2'/\beta$ is another basis of $\Lambda$ over $\Z[\omega]$, and it splits the filtration on $-\frac\pi2<\arg(\lambda s)<\frac{3\pi}2$. These two sectors and their translates by full turns cover all directions.
To have rational coefficients, replace $a$ by the representatives $a_r\in\Q$ of $ra$ modulo one, for $r$ prime to the denominator $N$ of $a$, and $\omega$ by $\omega^r$. The formulas for the monodromy are the same. In the direct sum of the $\varphi(N)$ systems take the columns $(\omega^{rj}\phi^{(r)})_r$, $0\le j<\varphi(N)$, for $\phi$ in the
given basis. They have rational monodromy, and the projection to $r=1$ gives the labels and their multiples by $\omega^j$. With several blocks take a common $N$ and form this sum after the tensor and symmetric powers. The lists of labels are closed under multiplication by $\omega$, which here means $(\omega^{r})_r$. The elements of $R_0$ below act as scalars on the whole sum,
and $\pi$ is the projection to $r=1$ followed by the value. So \eqref{eq4} holds in every component, and only $r=1$ contributes exponential coefficients.

Take rapid decay homology \cite{BE,Hien} of the annulus $|s|\ge2$ with coefficients in this lattice twisted by $e^{sx}$. It is locally constant in $x$ as long as no exponent $x-\rho$ vanishes. For large positive $x$ it is the fibre of the local system, generated by the contours in \eqref{eq2}. Hence continuation in $x$ acts by
automorphisms of a lattice. The integrands in \eqref{eq2} are regular for $|s|\ge2$, and no class there winds separately about $s=1$. This excludes $(0,e^x)$. The spans in question are subsystems. Without blocks the graded pieces for the degree in $V$ have $A_0=0$ and $Y$ constant.
\end{proof}
The entries have polynomial bit size along paths at inverse polynomial distance from the punctures, by the growth of \eqref{eq3}.

\section{Elimination}
\begin{lemma}\label{elim}
Suppose Theorem~\ref{main}(a) fails. There are a finite tuple $\boldsymbol c$ of elements of $F$ containing $\beta$, whose frames are calibrated as in Section~\ref{pass}, with $R_0=\Q[\boldsymbol c]$, and polynomials $f_1,\dots,f_N$ over $R_0$ in the coordinates of $X$, vanishing at $P$, such that the coefficients $p_{ij}$ of
$f_i(T^{-t}q)=\sum_jp_{ij}(q)t^j$ satisfy $\sum q_{ij}p_{ij}=b$ with $0\ne b\in R_0$. If (b) fails, the same holds with $b\,g(Z)$ in place of $b$, where $g\in\Q[Z]$ and $g(0)\ne0$. Here the $q_{ij}$ are polynomials in the coordinates and $Z^{-1}$ over $R_0$.
\end{lemma}
\begin{proof}
Choose $\boldsymbol c$ so that $W$ is defined over the algebraic closure $\overline K$ of $K=\Frac R_0$. Let $W_K$ be the closure of $P$ over $K$. Over $\overline K$ it is the union of the Galois conjugates of $W$. The points of a variety whose line lies in it form a closed subvariety, given by the vanishing of all
coefficients $p_{ij}$ for generators $f_i$ of the ideal. If $W_K$ contained a line, so would some conjugate of $W$, with a base point over $\overline K$. As $T$ is defined over $\Q$, so would $W$. Hence if (a) fails the $p_{ij}$ have no common zero, and the Nullstellensatz over $K$ gives the identity after clearing denominators. We include the equations of $X$ among the $f_i$.

If (b) fails, then $Z$ takes only values in $\Qb$ on the closed set $L$ of base points of lines in $W_K$, again by conjugation. The image $Z(L)$ is constructible. If it were infinite it would contain $\overline K$-points outside $\Qb$, as $\beta\in K$. So it is finite, and some $g\in\Q[Z]$ with $g(0)\ne0$ vanishes on $L$. Replace $g$ by
the power given by the Nullstellensatz.
\end{proof}
Let $r$ bound the degrees in $t$. Put $f_{i,k}=f_i(T^{-k\beta}\,\cdot)$. Its exponential coefficient on turn $k$ is $f_i(P)=0$. Interpolate each $f_i(T^{-t}\cdot)$ at $r+1$ of the points $k\beta$ and apply $\sum q_{ij}[t^j]$. Iteration over an interval $\mathcal I$ of turns as in \cite{Triple} and
\cite[Section 8]{Ord} gives, with $\mu=|\mathcal I|-r$,
\begin{equation}\label{eq4}
 b^\mu g^\mu=\sum_{|E|=r}\;\sum_{i\colon\mathcal I\setminus E\to\{1,\dots,N\}}H_{E,i}\prod_{k\in\mathcal I\setminus E}f_{i(k),k}.\end{equation}
For fixed $E$ the whole inner sum is one label. Its exponential coefficient vanishes on all turns of $\mathcal I\setminus E$. Degrees are $O(\mu)$ and heights have polynomial bit size. The entries of $\boldsymbol c$ are numbers here and need not be independent.

\section{The comparison}\label{pass}
We follow \cite[Sections 8--10]{Ord} and \cite[Sections 3--6]{One}, with their scales. In particular $R=\lceil W_*^{100}\rceil$, where $W_*$ denotes the parameter called $W$ there, the degree bounds are $d=O(W_*^7)$, and $\mu=O(W_*^{2+o(1)})$. We record what changes.

\paragraph{Calibration.} Let $D$ be the nilpotent derivation of labels with $DV_i=1$, $DK_0=I_0$, $DK_0'=I_0'$, and let $D_i,D_k'$ be its parts for the separate kernels. Near $s=0$
\[
 \cF(s)=\Psi(s)\,s^{-D}e^{-\gamma D}\prod_i\alpha_i^{-D_i}\prod_k(\lambda_k/2)^{-D_k'}\,\cB,
\]
with $\cB$ the diagonal of powers of $\beta$ from the weights and $\Psi$ a Laurent series over a number field. Without blocks of order $q\ge3$ its pole at zero has order at most $d$ and comes from $K_0'(\lambda s)\sim-1/(\lambda s)$. Consequently the constant of \eqref{eq3} at $x=\infty$ is
$H(D)\prod\alpha_i^{-D_i}\prod(\lambda_k/2)^{-D_k'}\cB$ with $H(s)=e^{-\gamma s}/\Gamma(1+s)$. In a rational Jordan basis of $D$, homogeneous for the weight, II, Theorem 9.4 calibrates $H(D)\cB$ chain by chain as in \cite[Lemma 4.2]{Gu}. Adjoin one factor $\alpha^{-D_i}$ or $(\lambda/2)^{-D_k'}$ at a time.
For $\omega^{-N}$ with $N$ rational nilpotent use $Y'=(w'/w)NY$ with $w(t)=\omega^{-1}+(1-\omega^{-1})t$. If $C$ is the constant already calibrated, the frame $w^NC$ equals $C$ at $t=1$ and is its own seed list. Its monodromy $C^{-1}e^{\beta N}C$ is rational. II, Corollary 8.8 calibrates its value
$\omega^{-N}C$ at the ordinary point $0$. Coefficients $\boldsymbol c$ enter by tensoring with symmetric powers of calibrated frames and projecting on outputs, as in \cite[Section 9]{Ord}. In case (I) the coefficients are $\beta$ and numbers $\log\alpha$. The matrix $\begin{pmatrix}1&0\\-\log\alpha&\beta\end{pmatrix}=\alpha^{-N}\mathrm{diag}(1,\beta)$, with $N$ the nilpotent $2\times2$ matrix with $Ne_1=e_2$, is calibrated by the step just described, starting from II, Lemma 9.1. In case (II) use \cite[Lemma~8]{Ord}.

For logarithmic kernels the regular part of the label $e^{bU}G_a$ is $x^{a+b}H(a+b)/H(a)$, since $sL(x^uH(u))=e^{uU}$ \cite[(2.1)]{Gu}. So the constant is $H(D)\Theta$, where $\Theta$ is multiplication by $1/H(a)$ on the logarithmic factors. Its entries lie in $\Q[\zeta(2),\dots,\zeta(M)]$. For $M=2$ they are rational after the weight normalization. For $M\ge3$ they are coefficients from $\boldsymbol c$ in case (II), entered as above.

For a Bessel block of order $q$ let $D$ be the nilpotent part with $Dy_j=qy_{j-1}$. From $\Gamma(w)^q=w^{-q}\Gamma(1+w)^q$ and \eqref{Kq} the regular part at $s=0$ is a convergent matrix times $s^{-D}e^{-\gamma D}(\lambda/q)^{-D}\Theta_q$ with
$\Theta_q=\exp\bigl(q\sum_{k\ge2}(-1)^k\zeta(k)(D/q)^k/k\bigr)$. Only $\zeta(2),\dots,\zeta(q-1)$ occur. For a Kummer block
\[
 \Gamma(a)U(a,1,z)=-\sum_{k\ge0}\frac{(a)_k}{k!^2}z^k\bigl(\log z+\psi(a+k)-2\psi(1+k)\bigr)
\]
\cite[13.2.9]{DLMF}, so the constant is $e^{-\gamma D}\lambda^{-D}e^{-\rho D}$ with $\rho=\psi(a)+\gamma$. By Gauss's theorem $\rho$ is a linear combination over $\Qb$ of $\pi$ and logarithms of algebraic numbers, so it lies in the field of case (I). In both cases the last factor is a polynomial in $D$ and in numbers from $\boldsymbol c$, which commutes with $D$, and it is entered on the output side as above. Here $\boldsymbol c$ contains all $\rho_r=\psi(a_r)+\gamma$ with $r$ prime to $N$. They are combinations of $\beta$ and numbers $\log\alpha$ with algebraic coefficients. Algebraic numbers act as
constant matrices over the fixed number field \cite[Section 1, Linear rules]{Ord}. The same rule covers the matrix $(\omega^{rj})_{r,j}$ that passes to the rational columns. It is invertible and algebraic, and it commutes with $D$.

\paragraph{Arithmetic passage.} Put $D^{\underline n}=D(D-1)\cdots(D-n+1)$ and $D^{\underline{-n}}=\bigl((D+1)\cdots(D+n)\bigr)^{-1}$ for $n\ge0$. By \eqref{eq2} the regular columns have the expansion $Y=\sum_{n\ge-d}G_nx^{-n}\cdot x^D C$ with $G_n=\Psi_nD^{\underline n}$, where $C$ is the
constant above. The system gives, for every $n$,
\begin{equation}\label{eq5}
 (n-A_0)G_n-G_nD=A_1G_{n-1}(D-n+1),\qquad S_n=S_{n-1}(D-n+1)+G_n,\end{equation}
with $G_n=S_n=0$ for $n<-d$, and $-\sum\pi S_nx^{-n}$ is the formal last row. For $n\ge1$ the operator on the left is invertible, since $n-A_0$ has eigenvalues $n,\dots,n+d$ and the remaining part is nilpotent of polynomial order. Its inverse has a denominator dividing a power of $\prod_{k\le d}(n+k)$ with
exponent $O(d)$, of polynomial bit size times $\log n$. The initial terms $n\le0$ are explicit. With Bessel blocks of order up to $q$ the pole has order at most $d'=(q-1)d$. Then $d$ is to be replaced by $d'$ in this paragraph, in the ranges of $n$, the eigenvalues, the clearing factor, the twist $z^d$ and the growth of the columns. As $d'=O(d)$, no estimate changes.

Choose $Q_0$ with $Q_0\eta_j$, $Q_0\alpha_i$, $Q_0\lambda_k/2$ and $Q_0/\lambda_k$ integral. Then
\[
 c_n=Q_0^{\,n+3d}\,(d!)^{d+1}\,\bigl((n+d)!\bigr)^{M+1}
\]
clears $G_j$ and $S_j$ for $j\le n$. Indeed the coefficient of order $2j$ of $I_0$ has denominator $4^j(j!)^2$, which divides $4^j(2j)!$. A harmonic number contributes a divisor of $j!$. The products of these factorials over the factors of a label divide $(n+d)!$ once each. The same holds for the exponentials and $\Ein$. The polar terms bring at most $d$
factors $1/\lambda_k$, and $D^{\underline{-m}}$ with $m\le d$ brings $(d!)^{d+1}$. The last two contributions have polynomial bit size in $W_*$. They are absent without Bessel kernels. A logarithmic factor of order $n_j$ and power $m_j\le M$ brings $n_j!\,n_j^{m_j}$. For $\sum n_j=n$ Legendre's formula gives $\sum_j v_p(n_j)\le v_p(n!)$, so the product divides $(n!)^{M+1}$. Here $M$ is fixed, which is essential.
For a Bessel block of order $q$ the coefficient of $s^{qk}$ has denominator dividing $q^{qk}(k!)^{2q-1}$, where $(k!)^q$ divides $(qk)!$ and $(k!)^{q-1}$ comes from the harmonic sums. For a Kummer block $(a)_k$ and $(a)_k\sum_{i<k}1/(a+i)$ have denominators dividing $N^k$, and $N^k(a)_k/k!$ is an integer, so $N^{2k}(k!)^2$ clears both series.
So the exponent $M+1$ is replaced by a fixed number that depends on the blocks. The bits of $c_n$ are $O(Mn\log n)$ and the depth of the twist grows by the factor $M+1$, still $o(\rho h)$. The entries satisfy $\|G_n\|\le e^{\mathrm{poly}}(C M)^n$ and $\|S_n\|\le e^{\mathrm{poly}}C^nn!$. So the bit counts
in the block rule are unchanged, as $d=o(n)$.

The sectorial map has a pole of order at most $d$ at $z=1/x=0$. Use the twisted map $c_nS^\nu z^d\,Y^{\rm s}$ in II, Propositions 6.16 and 6.17, where $S$ is the twist variable. The extra factor is a monomial in the marked letter $z$. It is not constant along a run in $x$. It is the horizontal map to the twist by the rank one
connection with form $-d\,dx/x$, which is basic rational away from $0$, so its graph is free by II, Theorem 7.14. Its depth at the target is at most $dA'=O(W_*^{9})$, which is $o(\rho h)$, and the width loss absorbs it together with the twist. On the positive tail the regular columns grow at most like $|x|^d$ times logarithms,
which changes the remainder only by a factor whose logarithm is polynomial in $W_*$. The rest of the argument in \cite[Section 5]{One} applies.

\paragraph{Complex passage, part (a).} The punctures are the eigenvalues of $-A_1$, namely the numbers $l\cdot\eta+a\cdot\alpha+\sum\epsilon_k\lambda_k$ with integral coefficients of size $O(R)$, and further sums of eigenvalues of the new blocks. There are $W_*^{O(1)}$ of them, separated by $W_*^{-O(1)}$ by the norm in a number field. This suffices for the stopping estimates,
since $W_*^{O(1)}=L^{o(1)}$. The system \eqref{eq3} has simple poles with residues of polynomial size. So its solutions are wide at the distances used, also where the exponents are rational and not integral. Inside, give the whole list of labels of degree at most $d$ one common fraction. By Lemma~\ref{int} its request does not depend on the
determination. No unipotence is needed. Outside, spend $b^\mu$ at each entry by \eqref{eq4}, with at most $r$ exceptional turns per term.

\paragraph{Complex passage, part (b).} Now $b^\mu g^\mu$ must be paid. The scalar comes from the reserve of \cite[Section 10]{Ord}. The factor $g^\mu$ is restored in the inner part as in \cite[Section 5]{Gu}. Replace $\eta_1$ by a fraction so that $\alpha_i=n_i\eta_1$ with $n_i\in\Z$, and put $n_0=0$, $c_0=\max|n_i|$, $w_i=V_i/B$.
The punctures lie in $\Z\eta_1$, and block $Z^l$ has its punctures in $[l-c_0d,l+c_0d]\eta_1$. Let $C$ be the change between the two determinations from the far side $+\infty\cdot\eta_1$ across a gap of this line.

\begin{lemma}\label{span}
Let $g\in\Q[Z]$ with $g(0)\ne0$, $\nu\ge1$ and $q=\nu\deg g$. On blocks $l_-\le l\le l_+$ let $\cL$ be spanned by $Z^lg^\nu w^a$, $|a|\le d$, and let $\cV$ be the sum of $\cL$ and
the span of all $Z^lw^a$ with $|a|\le d-1$. Then $C\cV=\cV$, and $C$ acts on a block whose punctures all lie on one side of the gap as the identity or as a full turn $T^{\pm1}$. If the gap
is farther than $q+c_0d+1$ from $l_-$ and $l_+$, then $\cV=\cL+C^{-1}\cL$.
\end{lemma}
\begin{proof}
By Lemma~\ref{int} $C$ preserves blocks and $C-1$ lowers degree. So $C\cV=\cV$. If the punctures of a block lie beyond the gap as seen from the base side, the two paths are homotopic in
their complement. If they lie before it, the paths differ by a full turn. Let $G\in\cV$. The residue of $CG$ modulo $g^\nu$ has degree at most $d-1$. In the coordinates
$w_0$ and $w_i-w_0$ the operator $1-T^{\pm1}$ is a difference in $w_0$ alone, and maps degree at most $d$ onto degree at most $d-1$. Solve $(1-T^{\pm1})A=CG$ modulo $g^\nu$. Represent $A$ by the
first $q$ and by the last $q$ powers of $Z$, which is possible as $g(0)\ne0$. By the distance condition $C$ is the identity on one representative and $T^{\pm1}$ on the other. Their
difference $G_0$, in the appropriate order, lies in $\cL$, and $CG_0\equiv CG$. Thus $C(G-G_0)\in\cL$.
\end{proof}
The local intervals have length $q+2c_0d=O(W_*^7)$, against a long interval of length at least $W_*^{100}$. The Green functions of \cite[(5.8)]{Gu} in the coordinate $x/\eta_1$ and his Lemma 5.3 use only Lemma~\ref{span}, this ratio and the wide bounds. The seam of $e^x$ stays on the
negative axis and plays no role in the inner part. The charges at the ends and at changes of region are those of \cite[Section 6]{Gu}. At pack $i$ use $\nu=i\mu$. Bessel kernels and the other blocks are excluded here. Section~\ref{sec:limits} explains what fails. With logarithmic kernels, pass first to the coordinates $w_0$, $w_i-w_0$ and the values of $\Ein_m$, in which $T$ translates $w_0$ alone. This change has degree at most $M$ and coefficients in $\Q[\zeta(2),\dots,\zeta(M),\log\alpha']$. The proof of Lemma~\ref{span} then applies with coefficients in $R_0$, since it divides only by rational numbers.

\begin{proof}[Proof of Theorem~\ref{main}]
If the theorem fails, Lemma~\ref{elim} gives \eqref{eq4}. The two passages and the iteration give a request on the compact column of a label $Z^{l_0}$ with
negligible deficit at width $TL^{-o(1)}$ and with the required bounds on length and energy. The column is $\beta^N(1,e^{x-\xi}-1)$ with $\xi=l_0\cdot\eta$. The horizontal map
$(y_0,v)\mapsto e^{\xi}\beta^{-N}(y_0+v)$ gives $e^x$, against \cite[Proposition 3.1]{Gu}.
\end{proof}

\section{Limits}\label{sec:limits}
The principle gives one line in $W$, not stability of $W$. There are proper closed subvarieties that contain a line and project onto the $T$-invariant coordinates. So it does not by itself give $\gamma$ transcendental over $F(u_1,u_2)$ for $u_1,u_2\in\cR$. In particular $\Ci(1)$ over $\Q(\pi,e^i,\Si(1))$, the triple
$e,\gamma,\Ein(1)$ over ordinary periods, and a relation $aK_0(\lambda)+bK_0'(\lambda)=1$ over $F$ remain open. All arguments must be algebraic. Values at a zero $j$ of $J_0$, and numbers such as $\log(j/2)$, are not covered.

This limit is structural for such nested constants. The method concerns the winding coordinate, and at a zero of $J_0$ the turn changes $Y_0(j)$ by a multiple of $J_0(j)=0$. Only $Y_0'(j)$ moves, together with $\gamma+\log(j/2)$, since $\tfrac\pi2Y_0'(j)=(\gamma+\log(j/2))J_0'(j)+\widetilde Y_0'(j)$ with $\widetilde Y_0$ an $E$-function \cite{Mahler}. So even a comparison at $j$ could separate $\gamma+\log(j/2)$ from the invariant values $j,J_1(j),\widetilde Y_0(j),\widetilde Y_0'(j)$, never $\log(j/2)$ from them. Transcendence of $\log(j/2)$ is the assertion $J_0(2e^a)\ne0$ for all algebraic $a$, a relation among invariant quantities of Schanuel type. A truncation of $J_0(2\sqrt Z)$ in the exponential label $Z$ does not help. Its error would have to act as zero in every pack, which needs coefficients of about $T^{10}$ bits, while the block rule allows $T^{1.01}$. The principle says nothing about relations among $T$-invariant coordinates, such as $\pi$ and $\Si(1)$, or $J_0(x)$ and $J_0'(x)$ over $F$.

\paragraph{Why $Y_0(x)$ itself is not reached.} If $Y_0(x)\in F$, the line of Theorem~\ref{main}(a) lies in $J_0=0$. To exclude this one would restore powers of $U=aI_0+bI_0'$ in the inner part, as $g^\nu$ is restored by Lemma~\ref{span}. Let $V=aK_0+bK_0'$, and on labels of degree $d$ in $U,V$ let $\cV=\mathrm{Sym}^d(U,V)$ and
$\cL_\nu=U^\nu\mathrm{Sym}^{d-\nu}(U,V)$. The identity $\cV=\cL_\nu+C^{-1}\cL_\nu$ does hold at the $k$-th gap when $2\nu\le d$ and $\nu\le\min(k,d+1-k)$. This is not enough. In \cite[Lemmas 5.2 and 5.3]{Gu} the restored labels are spread over lists, each preserved by every crossing outside an interval that is short compared with the whole range of punctures. Such a list is preserved on both sides of its interval, hence by a full turn.
On $\cV$ the turn is a single Jordan block, so the lists would have to be among the $\cL_\nu$. The line $\cL_d$ spanned by $U^d$ is fixed by every crossing, but it does not satisfy the span identity for $d\ge2$. For $0<\nu<d\le10$ we checked that every gap moves every $\cL_\nu$. So the interval is the whole range.

With a single interval the method loses too much. Let $s_*$ and $s_1$ be the shifts of $\cV$ and of $\cL_\nu$. Crossing a gap exchanges them in either order, and both exchanges must be superharmonic, so $s_*+s_1$ is superharmonic. On the outer circle $s_*\ge1$ and $s_1\ge0$. So $s_*+s_1\ge1$ inside, and the common value on the real segment is at least $\frac12$. A path in a pack reaches the real segment with probability about $\frac12$, so each pack would lose a fixed proportion of the width. After
$\lceil20\log_2L\rceil$ packs the width is at most $TL^{-c}$ with a fixed $c>0$, while the obstruction \cite[Proposition 3.1]{Gu} needs $TL^{-o(1)}$. So the transcendence of single values $Y_n(x)$, $K_n(\lambda)$, and of $\int_0^\infty e^{-xt}(1+t^2)^{-1/2}dt$, is not proved by this method.

Counting arguments give a weaker statement without any comparison input. Let $\Gamma\subset\Qb^\times$ be a group of rank $r$. For $x/2\in\Gamma$ outside at most $r+2$ pairs $\pm x$, the numbers $J_0(x),J_0'(x),Y_0(x)$ are algebraically independent. Indeed the triples $J_0(x),J_0'(x),S_0(x)$ for different pairs are jointly independent over $\Qb$ \cite[Proposition 4.1]{KrisCE}, and
$\frac\pi2Y_0=J_0\cdot(\gamma+\log\frac x2)+S_0$. The field generated over $\Qb$ by $\pi$, $\gamma$ and the logarithms of $\Gamma$ has transcendence degree at most $r+2$. Go through the pairs in turn and discard a pair if its triple is dependent over this field and the triples kept before. Each discarded pair lowers the degree by at least one. This is the method of \cite[Section 6]{KrisCE}.

Three further restrictions are structural. The power $M$ of the logarithm must be fixed, since the clearing factor grows with it. Kernels with finite local monodromy, such as $K_\nu$ with $\nu\notin\Z$ and $\Gamma(a,\alpha)$ with $a\in\Q\setminus\Z$, give no growth in the winding number. In Theorem~\ref{main}(b) the exceptional values of $e^{-\eta}$ form a finite set, but over $F$ they may be transcendental. Then $g$ has coefficients in $R_0$, and the span identity in Lemma~\ref{span} holds only after multiplication by a power of $g(0)$ and of the leading coefficient of $g$. That power would have to be paid at every crossing of the real segment in an inner part, and the number of crossings is not bounded polynomially. This is why $F(e^{\eta},u)$ is out of reach.

\paragraph{Checks.} The scripts verify Lemma~\ref{int} numerically for eight pairs of kernels without Bessel functions and for four systems with them. They verify Lemma~\ref{span} exactly modulo a large prime in nine cases with $d\le2$, together with its failure
at the end of the range, and the formula in Corollary~\ref{values}(v) in four cases. A further script verifies \eqref{eq5} and the clearing factor exactly for six systems with Bessel kernels. The last verifies \eqref{eq6} for $m\le5$, Powers' identity for $n\le6$, rationality of the turn on logarithmic kernels for $M\le6$, the divisibility by $(n!)^{M+1}$ in 4,788 cases, and Lemma~\ref{int} numerically for four systems with logarithmic kernels. A script added in version 2 verifies numerically that all loop matrices are integral in the lattices above for Bessel blocks of order $2,3,4,5$ and for Kummer blocks with denominators $3,4,5,6$, and the expansion used in Corollary~\ref{pairs} for $n\le4$. Another checks exactly for $d\le10$ that every gap moves every $\cL_\nu$ with $0<\nu<d$. None of them tests the comparison estimates.

\paragraph{Disclosure.} This paper was developed and written primarily by Anthropic's Claude under the author's direction. No part has been checked and understood by a human. The results are
conditional on recent preprints whose proofs were not verified here. The ancillary scripts are finite checks and are not part of any proof.

\end{document}